\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.1in,top=1.02in,bottom=1.02in,headheight=15pt,headsep=15pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,newpxtext,newpxmath,microtype}
\usepackage{xcolor,fancyhdr,enumitem,titlesec,needspace}
\definecolor{ink}{HTML}{153D53}
\definecolor{link}{HTML}{106660}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdfauthor={Serafim Batzoglou},
 pdftitle={The Galvin Property Can Change for a Fixed Supercompact Measure},
 pdfsubject={Relative independence for normal fine ultrafilters at a singular cardinal},
 pdfkeywords={Galvin property, supercompactness, singular cardinals, good scales, forcing}]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.6em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .5ex minus .3ex}{1.0ex}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.05em,topsep=4pt,itemsep=2pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\topic}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace\ignorespaces}
\newcommand{\Pow}{\mathcal P}
\newcommand{\D}{P_\kappa(\lambda)}
\newcommand{\seq}[1]{\langle #1\rangle}

\newcommand{\lfun}{\,{}^\kappa\lambda}
\newcommand{\rest}{\mathbin{\upharpoonright}}
\newcommand{\V}{\mathsf V}
\newcommand{\W}{\mathsf W}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\G}{\mathbb G}

\newcommand{\im}{^{\prime\prime}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\cf}{cf}

\title{The Galvin Property Can Change for a Fixed Supercompact Measure}
\author{Serafim Batzoglou}
\date{24 December 2026}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
{\LARGE\bfseries\color{ink}The Galvin Property Can Change\\[3pt]
for a Fixed Supercompact Measure\par}
\medskip
{\large\href{https://orcid.org/0009-0009-1513-8452}{Serafim Batzoglou}\par}
\smallskip
{\small Proof and manuscript developed with \textbf{GPT 6.3 Astra} in OpenAI Codex\par}
{\small 24 December 2026\par}
\end{center}

\begin{abstract}
Given $2^\lambda$ sets in a supercompactness measure on $P_\kappa(\lambda)$,
can one choose $2^\kappa$ whose intersection still belongs to the measure?
We prove the relative independence conjectured by Benhamou and Weltsch.
Starting from two supercompact cardinals, without assuming GCH, we construct
a model with a supercompact $\kappa$ and a singular strong limit $\lambda$
of cofinality $\kappa$ in which selection succeeds for every such measure.
A forcing extension preserves all cardinals, cofinalities, subsets of
$\lambda$ and all these measures. Yet one new family witnesses failure
for every measure at this pair, including every original measure.
In both models $2^\kappa=\kappa^+$ and $2^\lambda=\lambda^+$.
For the positive result we apply a two-cardinal transfer principle to
names for bounded restrictions of sets. For failure alone one supercompact
cardinal suffices. We formalize the construction of the two models in Lean~4.
\end{abstract}

\section{The question and the change of universe}\label{s:intro}

Fix cardinals $\theta\le\rho$ and a filter $U$ on a set $D$. Write
$\Gal(U,\theta,\rho)$ if every sequence $\seq{A_\xi:\xi<\rho}$ of
members of $U$ admits $I\in[\rho]^\theta$ with
$\bigcap_{\xi\in I}A_\xi\in U$. Thus the size of the selected family is
the first cardinal parameter. The sequence may contain repetitions.

We consider $D=\D=[\lambda]^{<\kappa}$ for uncountable regular
$\kappa<\lambda$. By a \emph{supercompactness measure} on $D$ we mean
a normal fine $\kappa$-complete ultrafilter. When $\cf(\lambda)=\kappa$
and $2^{<\lambda}=\lambda$, Benhamou and Weltsch
\cite[Theorems 3.16 and 3.18]{BW} proved
\[
 \Gal(U,\kappa,2^\lambda)
 \qquad\text{and}\qquad
 \neg\Gal\bigl(U,(2^\kappa)^+,2^\lambda\bigr).
\]
They asked in \cite[Question 3.19]{BW} whether selection of $2^\kappa$
must succeed or must fail, and conjectured independence. When
$2^\kappa=\kappa^+$ this is the only cardinal strictly between their
two bounds.

\begin{theorem}\label{thm:main}
Relative to the consistency of two supercompact cardinals, there is a model
$\W$ of $\mathsf{ZFC}$ with a set-forcing extension $\W[K]$ and
cardinals $\kappa<\lambda$ with the following properties.
\begin{enumerate}
\item In both models $\kappa$ is supercompact, $\lambda$ is a singular
strong limit of cofinality $\kappa$, $2^\kappa=\kappa^+$ and
$2^\lambda=\lambda^+$.
\item In $\W$, every supercompactness measure $U$ on $\D$ satisfies
$\Gal(U,2^\kappa,2^\lambda)$.
\item The passage from $\W$ to $\W[K]$ preserves all cardinals and
cofinalities and adds no subsets of $\lambda$. Every such $U$ in $\W$
remains a supercompactness measure on $\D$.
\item In $\W[K]$ there is a family of $\lambda^+$ distinct sets
belonging to every supercompactness measure on $\D$ such that the
intersection of any $\kappa^+$ of them misses a fine cone. In particular,
$\Gal(U,2^\kappa,2^\lambda)$ fails for every such $U$ in $\W[K]$.
\end{enumerate}
\end{theorem}

For a fixed old $U$, the set $U$ and its inclusion order are the same
in both models. Even the collections of $\kappa^+$-sized subfamilies
of $U$ agree. What changes is the supply of $\lambda^+$-sized families
from which a selection must be made. The theorem concerns a fixed pair
$(\kappa,\lambda)$, with both answers realized for the very same $U$.

\Needspace{4.7\baselineskip}
\topic{Conventions on measures}
For $a\in D$ write $C(a)=\{x\in D:a\subseteq x\}$ and abbreviate
$C(\{\xi\})$ by $C_\xi$ when referring to a single ordinal $\xi$.
Fineness requires all singleton cones. A $\kappa$-complete filter is closed
under intersections of fewer than $\kappa$ sets. Normality requires
closure under the diagonal intersection
\[
 \mathop{\triangle}_{\xi<\lambda} A_\xi
 =\{x\in D:(\forall \xi\in x)\ x\in A_\xi\}.
\]
For a normal ultrafilter, fineness together with $\kappa$-completeness
is equivalent to requiring all $C(a)$,
as in Goldberg \cite[Definition 2.15]{Goldberg}. Indeed, index fewer
than $\kappa$ sets by the elements of $a$, fill the other positions
with $D$, and intersect the diagonal intersection with $C(a)$.

The distinction matters if fineness is read literally as in
\cite[Definition 2.3]{BW}. For example, a supercompactness measure
on $P_\nu(\lambda)$ for $\nu<\kappa$ induces by inclusion a normal
singleton-fine ultrafilter on $D$ concentrated on sets of size below
$\nu$. It omits $C(a)$ when $|a|=\nu$. Our examples answer both
necessity questions even within the class of supercompactness measures.
The universal quantifier in part~(ii) refers to this class.

\topic{Idea of the proof}
A function with domain $\kappa$ can record the restrictions of a
subset of $D$ to progressively larger bounded domains. To take a limit
of such functions along $U$, we need few possible values at each
coordinate and we need the limiting function to belong to the family.
There is a further issue. If $x\cap\kappa=\delta$, normality controls
the coordinates strictly below $\delta$, whereas membership of $x$
may first be decided at $\delta$ itself. We arrange that on a club
the earlier coordinates determine the value at that very stage.

We first isolate this sufficient condition. We then force it for all
relevant families in an intermediate universe, adapting the forcing
of L\"ucke, Motto Ros and Schlicht \cite[Section 3]{LMSch}. The higher
supercompact cardinal gives a transfer principle by an argument of
Eskew and Hayut \cite{EH}. Applying it to names lets us treat even
sequences introduced by the full iteration at the lower cardinal.
In the other direction we use the forcing of Levine and Mildenberger
\cite[Section 2.3]{LM} to add a good sequence. This changes the answer
by introducing a long family whose coordinate ranges cannot be small.
Related uses of trees to obtain failure for ultrafilters on $\kappa$
appear in Benhamou, Garti and Shelah \cite{BGS}.

\section{A selection lemma for bounded restrictions}\label{s:selection}

Suppose $\cf(\lambda)=\kappa$. Fix a strictly increasing continuous sequence
$\seq{\lambda_i:i<\kappa}$ of cardinals cofinal in $\lambda$ with
$\lambda_0>\kappa$. Put $D_i=P_\kappa(\lambda_i)$.
Every member of $D$ is bounded in $\lambda$, so $D=\bigcup_{i<\kappa}D_i$.
For a set $I\subseteq{}^\kappa S$ of functions into any set $S$, let
\[
 T_i(I)=\{f\rest i:f\in I\},\qquad
 T(I)=\bigcup_{i<\kappa}T_i(I),\qquad
 [T(I)]=\{g\in{}^\kappa S:(\forall i<\kappa)\ g\rest i\in T_i(I)\}.
\]
We use the topology given by fixing initial segments of length below
$\kappa$. Thus $[T(I)]$ is the closure of $I$.

\begin{lem}\label{lem:projection}
For any club $C\subseteq\kappa$ and supercompactness measure $U$ on
$D$, for $U$-almost every $x$ there is a nonzero limit ordinal
$\delta\in C$ with $x\cap\kappa=\delta$ and $x\in D_\delta$.
\end{lem}
\begin{proof}
For each $\xi<\lambda$ fix $h(\xi)<\kappa$ with $\xi<\lambda_{h(\xi)}$.
Take the diagonal intersection of the cones $C_{h(\xi)}$. Then for
each $\xi\in x$ we have $h(\xi)\in x\cap\kappa$. In a second diagonal
intersection require for each $i\in x\cap\kappa$ that $x$ contain
every ordinal below $i$, the ordinal $i+1$, and the least point of $C$
strictly above $i$. Each coordinate imposes fewer than $\kappa$ fine
requirements. Also require $0\in x$.

Now $x\cap\kappa$ is a nonzero limit ordinal $\delta<\kappa$, and
$C\cap\delta$ is unbounded in $\delta$. Hence $\delta\in C$.
For each $\xi\in x$ we have $h(\xi)<\delta$, so $x\subseteq\lambda_\delta$.
\end{proof}

\begin{prop}[Benhamou--Weltsch bounds]\label{prop:bounds}
Suppose $\cf(\lambda)=\kappa<\lambda$ and $\lambda$ is strong limit.
For every supercompactness measure $U$ on $D$,
\[
 \Gal(U,\kappa,\lambda^+)
 \qquad\text{and}\qquad
 \neg\Gal\bigl(U,(2^\kappa)^+,2^\lambda\bigr).
\]
\end{prop}

\begin{proof}
We give direct proofs of \cite[Theorems 3.16 and 3.18]{BW} in this setting.
Benhamou and Weltsch credit Goldberg for the proof of the second bound.
For a sequence
$\seq{A_\xi:\xi<\lambda^+}$ in $U$, partition the indices at level
$i$ by equality of $A_\xi\cap D_i$. There are at most
$2^{2^{\lambda_i}}<\lambda$ classes at each level. The union, over
all levels, of all classes of size at most $\lambda$ has size at most
$\lambda$. Take $\xi_*$ outside that union and choose distinct
$\xi_i$ for $i<\kappa$ with
\[
 A_{\xi_i}\cap D_i=A_{\xi_*}\cap D_i .
\]
Diagonally intersect the $A_{\xi_i}$ at the first $\kappa$ positions,
using $D$ elsewhere, and intersect with $A_{\xi_*}$ and the set
from Lemma~\ref{lem:projection} for $C=\kappa$. Each $x$ in the result
belongs to all $A_{\xi_i}$. For $i<x\cap\kappa$ this follows by
diagonal intersection. For $i\ge x\cap\kappa$ it follows from the trace
equality since $x\in D_i$.

For the other bound fix injections $d_i:\Pow(\lambda_i)\to\lambda$.
To $Z\subseteq\lambda$ associate
\[
 f_Z(i)=d_i(Z\cap\lambda_i),\qquad
 B_Z=\{x\in D:f_Z[x\cap\kappa]\subseteq x\}.
\]
The functions $f_Z$ are distinct. Each $B_Z$ is in $U$ by diagonal
intersection of the cones $C_{f_Z(i)}$, with $D$ elsewhere.
If $\bigcap_{Z\in\mathcal Z}B_Z\in U$, then for each $i<\kappa$
some $x$ in this intersection contains $i$ and hence every value
$f_Z(i)$ for $Z\in\mathcal Z$. Thus fewer than $\kappa$ values
occur in each coordinate, giving $|\mathcal Z|\le\kappa^\kappa=2^\kappa$.
\end{proof}

The same reasoning shows what would refute selection at $\kappa^+$.
It suffices to find $2^\lambda$ functions such that every $\kappa^+$ of
them take at least $\kappa$ different values at some coordinate. We construct such
a family in Section~\ref{s:negative}. For the positive result we need
control of the limits of rows as well as the number of values.

\begin{lem}[Selection]\label{lem:selection}
Suppose $\varnothing\ne I\subseteq{}^\kappa S$ and
$\seq{A_f:f\in I}$ is a family of subsets of $D$. Assume
\begin{enumerate}
\item $|T_i(I)|<\kappa$ for every $i<\kappa$,
\item $[T(I)]=I$, and
\item for some club $C\subseteq\kappa$, all $i\in C$ and $f,g\in I$,
\[
 f\rest i=g\rest i\quad\Longrightarrow\quad A_f\cap D_i=A_g\cap D_i .
\]
\end{enumerate}
Then for every supercompactness measure $U$ on $D$ containing all the
$A_f$, the intersection $\bigcap_{f\in I}A_f$ belongs to $U$.
\end{lem}
\begin{proof}
If the intersection is outside $U$, there is $Y\in U$ consisting of
points $x$ as in Lemma~\ref{lem:projection} for which we can choose
$f_x\in I$ with $x\notin A_{f_x}$. Write $\delta_x=x\cap\kappa$ on $Y$.
For each $i<\kappa$ the values of $f_x(i)$ lie in a set of size at most
$|T_{i+1}(I)|<\kappa$. Exactly one value $g(i)$ occurs on a set
$Y_i\in U$ of points of $Y$, by completeness and ultrafilterhood.
For every $i<\kappa$ the set $Y\cap\bigcap_{j<i}Y_j$ is nonempty.
Consequently $g\rest i\in T_i(I)$, whence $g\in I$ by (ii).

Diagonally intersect the $Y_i$, using $D$ at positions in
$\lambda\setminus\kappa$. Intersect the result with $Y$ and $A_g$,
and take $x$ in this measure-one set. Then
$f_x\rest\delta_x=g\rest\delta_x$. Since $\delta_x\in C$ and
$x\in D_{\delta_x}$, clause~(iii) gives $x\in A_{f_x}$, a contradiction.
\end{proof}

There is a reason to impose (iii) at limit levels. Another diagonal
intersection gives $\lambda_i\in x$ for each $i\in x\cap\kappa$
almost everywhere. By continuity such $x$ are unbounded in
$\lambda_{\delta_x}$. Agreement of the traces on every earlier $D_i$
alone therefore need not decide membership of $x$.

\section{Forcing closed subfamilies with few restrictions}\label{s:thin}

In this section $\kappa$ is any regular uncountable cardinal satisfying
$\kappa^{<\kappa}=\kappa$. We will apply the construction after collapsing
a singular cardinal to $\kappa$. The following lemma concerns ground
model families. Section~\ref{s:positive} explains how to handle families
which first appear in the extension.

\begin{lem}\label{lem:product}
There is a $\kappa$-directed closed, $\kappa^+$-cc forcing $\Q$ such
that for each ground model $X\subseteq{}^\kappa\kappa$ of size $\kappa^+$
the extension contains $I\in[X]^{\kappa^+}$ and a club $C\subseteq\kappa$
satisfying
\begin{align}
 &|T_i(I)|<\kappa\quad(i<\kappa),\qquad [T(I)]=I,\label{eq:thin}\\
 &i\in C,\ f,g\in I,\ f\rest i=g\rest i
      \quad\Longrightarrow\quad f(i)=g(i).\label{eq:club}
\end{align}
If $\beta>\kappa$ is inaccessible, $|\Q|<\beta$.
\end{lem}

We call a forcing $\kappa$-directed closed when every directed set of
fewer than $\kappa$ conditions has a lower bound. Stronger conditions
are smaller. The construction is closely related to the partial order
$\mathbb K(A)$ of \cite[Definition 3.1 and Lemmas 3.4, 3.8]{LMSch},
which covers a given set by the branch sets of $\kappa$ trees. We select
one large subfamily and record a closed set of levels at which its
branches cannot first split. Recording those levels gives
\eqref{eq:club}. We include the proof, in particular the argument
excluding extra branches in the full product.

\begin{proof}[Proof of Lemma~\ref{lem:product}]
\textit{One coordinate.}
Fix $X$ as in the lemma. From $X$ remove the union of $X\cap N$
over all basic open sets $N$ meeting $X$ in at most $\kappa$ points.
There are only $\kappa$ basic open sets. Thus the remainder $Y$ has
size $\kappa^+$, and every basic open set meeting $Y$ contains
$\kappa^+$ members of $Y$.

Besides a greatest condition, the forcing $\Q_X$ consists of pairs
$p=(s_p,c_p)$ with $s_p$ a nonempty subset of $Y$ of size below
$\kappa$, and $c_p$ a nonempty closed bounded subset of $\kappa$.
Call the functions in $s_p$ labels and put $\delta_p=\max c_p$.
The pair must satisfy two conditions.
\begin{enumerate}
\item distinct labels have distinct restrictions to $\delta_p$,
\item whenever $i\in c_p$ and $f,g\in s_p$ agree below $i$, they agree at $i$.
\end{enumerate}
Set $q\le p$ if $s_q\supseteq s_p$, $c_q\cap(\delta_p+1)=c_p$ and
\begin{equation}\label{eq:freeze}
 T_{\delta_p+1}(s_q)=T_{\delta_p+1}(s_p).
\end{equation}
Restriction of \eqref{eq:freeze} to shorter lengths gives transitivity.
The successor in this equation ensures that the value at the old
maximum is preserved.

Heights can be increased arbitrarily by appending one larger ordinal
to $c_p$. Given $Z\subseteq Y$ of size at most $\kappa$, choose a label
in $Y\setminus Z$ agreeing through $\delta_p$ with a current label.
Add it and append a new height strictly above $\delta_p$ and all first
disagreements of distinct labels in the enlarged set. At the old levels
(ii) follows from agreement through $\delta_p$, and at the new height
it follows from (i). In particular the generic set of labels is
unbounded in a fixed enumeration of $Y$ of length $\kappa^+$.

\smallskip\noindent
\textit{Closure and compatibility.}
Let $E$ be directed of size less than $\kappa$, ignoring the greatest
condition. If nothing remains, the greatest condition suffices.
Otherwise take $s=\bigcup_{p\in E}s_p$ and
$c=\bigcup_{p\in E}c_p$. The closed sets are comparable by end extension,
so $c$ is closed below $\delta=\sup_{p\in E}\delta_p$. Adjoin $\delta$
if necessary. Every pair of distinct labels in $s$ occurs together in some condition of
$E$ and hence is separated below $\delta$. To verify (ii) at an old
level, take a common extension in $E$ of conditions witnessing that
level and the two labels. The same directedness gives \eqref{eq:freeze}
for each old condition. Thus $(s,c\cup\{\delta\})$ is a lower bound.

There are at most $\kappa$ possibilities for
$(c_p,T_{\delta_p+1}(s_p))$. Two conditions with the same data are
compatible. Take the union of their labels, keep the old closed set,
and append a height separating all distinct labels. As in the argument
for adding a label, equality of the two sets of restrictions ensures
(ii) for every pair at every old level, including the maximum.

\smallskip\noindent
\textit{The product.}
Take $\Q$ to be the product of the $\Q_X$ for all the indicated $X$,
with supports of size less than $\kappa$. Coordinatewise lower bounds
give $\kappa$-directed closure. Given $\kappa^+$ conditions, use the
generalized $\Delta$-system lemma on their supports, using
$\kappa^{<\kappa}=\kappa$. On the common root there are at most
$\kappa^{<\kappa}=\kappa$ patterns of the compatibility data just
described. Two conditions with matching data on the root admit a
common extension. This proves the chain condition. If $\beta$ is
inaccessible above $\kappa$, then
$|{}^\kappa\kappa|=2^\kappa<\beta$, so the index set, the factors
and the entire product have size below $\beta$.

Work in the product extension. In coordinate $X$ let $I$ and $C$ be
the unions of the label sets and of the closed sets, respectively.
By the density statements and preservation of $\kappa^+$, $|I|=\kappa^+$.
End extension and unbounded heights make $C$ club. For each $i<\kappa$,
a generic condition of height at least $i$ in this coordinate fixes
$T_i(I)$ by \eqref{eq:freeze}, proving the width bound. A common
strengthening of conditions witnessing any two labels and any point
of $C$ gives \eqref{eq:club}.

\smallskip\noindent
\textit{No additional branches.}
Suppose a product condition forces that $\dot b$ belongs to
$[T(I)]\setminus I$. Strengthen it to $p_0$ nontrivial in coordinate
$X$. Recursively choose $p_{n+1}\le p_n$ for $n<\omega$. Write
$(s_n,c_n)=p_n(X)$ and $\delta_n=\max c_n$. For each $f\in s_n$,
$p_n$ forces that $\dot b\ne f$. Using closure, successively decide
a coordinate of disagreement for each of the fewer than $\kappa$
labels in $s_n$. Then raise the height at $X$ above $\delta_n$ and
all these coordinates to obtain $p_{n+1}$.

Set $\delta_*=\sup_{n<\omega}\delta_n<\kappa$. Take the specific
lower bound above at coordinate $X$, with labels $\bigcup_n s_n$ and
maximum $\delta_*$, and take lower bounds elsewhere. The resulting
condition forces
\[
 T_{\delta_*}(I)=T_{\delta_*}\Bigl(\bigcup_{n<\omega}s_n\Bigr)
 \quad\text{and}\quad
 \dot b\rest\delta_*\notin T_{\delta_*}\Bigl(\bigcup_{n<\omega}s_n\Bigr).
\]
The first assertion follows from \eqref{eq:freeze}. For the second,
each label appears at a finite stage and a disagreement with it was
forced below $\delta_*$ at the next stage. This contradicts the assertion that $\dot b$ is a branch.
\end{proof}

\section{Matrix transfer from two supercompact cardinals}\label{s:ground}

For $\kappa<\mu<\lambda$ write $(*)_{\kappa,\mu,\lambda}$ for the following assertion.
\begin{equation*}\tag{$*$}\label{eq:matrix}
 \text{For every } a:\lambda^+\times\kappa\longrightarrow\lambda
 \text{ there is } J\in[\lambda^+]^{\mu^+}
 \text{ with } |a[J\times\kappa]|\le\mu .
\end{equation*}
Thus we seek $\mu^+$ rows that together use at most $\mu$ entries.
The target $\mu$ must work for all matrices at once. We adapt the
reflection and coloring argument of Eskew and Hayut
\cite[Lemma 3.1]{EH}. Iterating the power-set operation ensures that
the two singular cardinals are strong limits without assuming GCH.

For an infinite cardinal $\xi$ put $b_0(\xi)=\xi$ and
$b_{i+1}(\xi)=2^{b_i(\xi)}$, taking suprema at limit stages.

\begin{prop}\label{prop:ground}
Suppose $\kappa<\beta$ are supercompact. For $\lambda=b_\kappa(\beta)$
there is a cardinal $\mu$ such that
\begin{enumerate}
\item $\kappa$ is supercompact and $\kappa<\mu<\beta<\lambda$,
\item $\beta$ is inaccessible, and $\mu,\lambda$ are singular strong
limits of cofinality $\kappa$,
\item $(*)_{\kappa,\mu,\lambda}$ holds.
\end{enumerate}
\end{prop}

\begin{proof}
For each cardinal $\alpha\in(\kappa,\beta)$ put
$\mu_\alpha=b_\kappa(\alpha)$. Inaccessibility of $\beta$ gives
$\kappa<\mu_\alpha<\beta<\lambda$. Both $\mu_\alpha$ and $\lambda$
are strong limits of cofinality $\kappa$, since the iterations are
strictly increasing and continuous and $\kappa$ is regular.

Suppose every candidate $\mu_\alpha$ fails~\eqref{eq:matrix}.
Choose a sequence $\vec a=\seq{a_\alpha:\kappa<\alpha<\beta,\
\alpha\text{ a cardinal}}$ of counterexamples. Thus
$a_\alpha:\lambda^+\times\kappa\to\lambda$ takes more than
$\mu_\alpha$ values on any $\mu_\alpha^+$ rows.

Take a supercompactness ultrapower $j:V\to M$ with critical point
$\beta$, $j(\beta)>\lambda^+$ and ${}^{\lambda^+}M\subseteq M$.
Closure puts $X=j\im\lambda^+$ and its increasing enumeration in $M$.
It also gives agreement on subsets of ordinals and on cardinals
through $\lambda^+$. In particular,
\[
 (b_\kappa(\beta))^M=\lambda,\qquad
 (\lambda^+)^M=\lambda^+,\qquad
 j(\lambda)=\sup_{i<\kappa}j(b_i(\beta)).
\]
For the first equality use induction on $i\le\kappa$. At each successor
step an enumeration of $\Pow(b_i(\beta))$ of length $b_{i+1}(\beta)<\lambda$
belongs to $M$ by closure. The last equality uses $j(\kappa)=\kappa$.

In $M$, the cardinal $\beta$ is an index of $j(\vec a)$.
At this index the target is $(b_\kappa(\beta))^M=\lambda$, so
$a^*=j(\vec a)(\beta)$ maps $j(\lambda^+)\times\kappa$ into $j(\lambda)$
and takes more than $\lambda$ values on every $\lambda^+$ rows.
Since $X$ has order type $\lambda^+$ in $M$,
$|a^*[X\times\kappa]|^M=\lambda^+$.
For some $i<\kappa$ there are $\lambda^+$ distinct values below
$j(\theta)$, where $\theta=b_i(\beta)$. Otherwise the
range on these rows would be a union of $\kappa$ sets of size at most
$\lambda$. Note that $\beta\le\theta<\lambda$.

In $V$ choose pairs $(\xi_\eta,t_\eta)\in\lambda^+\times\kappa$
for $\eta<\lambda^+$ so that the values $a^*(j(\xi_\eta),t_\eta)$
increase strictly below $j(\theta)$. Use the first $\lambda^+$ values
in increasing order and the enumeration of $X$. For each $\eta<\zeta$
there is a cardinal $\alpha\in(\kappa,\beta)$ such that
\[
 a_\alpha(\xi_\eta,t_\eta)<a_\alpha(\xi_\zeta,t_\zeta)<\theta .
\]
Indeed the image of this existential assertion holds in $M$ with
witness $\beta$, since $j$ fixes both column indices.

Color $\{\eta,\zeta\}$ by the least such $\alpha$. There are at most
$\beta\le\theta$ colors. Apply the Erd\H{o}s--Rado theorem
\cite[Theorem 10 of the preprint]{EHearly} with regular cardinal
$\theta^+$ and $\theta$ colors to get
$(2^\theta)^+\longrightarrow(\theta^+)^2_\theta$.
Since $2^\theta<\lambda$, this gives a homogeneous set $H$ of size $\theta^+$. For its common color $\alpha$, the values
$a_\alpha(\xi_\eta,t_\eta)$ for $\eta\in H$ are $\theta^+$ distinct
ordinals below $\theta$, a contradiction.
\end{proof}

For the transfer itself, regularity of $\kappa$ suffices at the lower
cardinal. At $\beta$ we used inaccessibility and $\lambda^+$-supercompactness.
Appendix~\ref{s:huge} gives another way to obtain clauses~(i)--(iii).

\section{The model in which selection succeeds}\label{s:positive}

\begin{theorem}\label{thm:positive}
Suppose $\V$ satisfies clauses~\textup{(i)--(iii)} of
Proposition~\ref{prop:ground}. There is a forcing extension $\W$ in
which $\kappa$ is indestructibly supercompact under $\kappa$-directed
closed forcing, $\lambda$ is a singular strong limit of cofinality
$\kappa$, $2^\kappa=\kappa^+$ and $2^\lambda=\lambda^+$. Moreover, for
every sequence $\seq{A_\xi:\xi<\lambda^+}$ of subsets of $D$ there
is $L\in[\lambda^+]^{\kappa^+}$ such that, for every supercompactness
measure $U$ on $D$,
\begin{equation}\label{eq:uniform}
 \bigl[(\forall \xi\in L)\ A_\xi\in U\bigr]
 \quad\Longrightarrow\quad
 \bigcap_{\xi\in L}A_\xi\in U .
\end{equation}
\end{theorem}

Notice the order of quantifiers. The choice of $L$ depends on the
sequence alone. Consequently the Galvin property
also holds for the intersection of any nonempty collection of these
measures. Apply \eqref{eq:uniform} to a sequence in the intersection.

\begin{proof}
\textit{The iteration.}
Let $\operatorname{Col}(\delta,\tau)$ denote the partial functions
from $\delta$ to $\tau$ of size less than $\delta$, ordered by extension,
for $\delta$ regular and $\delta\le\tau$. The generic union maps
$\delta$ onto $\tau$ by the dense requirements for the domain and
range. Unions give lower bounds for directed sets of size less than
$\delta$. All factors below are computed in the universe in which
they are used.

First perform the Laver preparation of size $\kappa$ \cite{Laver},
and then force with $\operatorname{Col}(\kappa,\mu)$. Write $V_1$ for the resulting
model. In the prepared universe $\mu$ remains a strong limit of cofinality
$\kappa$. Indeed the preparation preserves the regularity of $\kappa$,
so a fixed increasing cofinal $\kappa$-sequence still witnesses this
cofinality, and counting names preserves the strong limit property. In particular
$\mu^{<\kappa}=\mu$, since shorter sequences in $\mu$ are bounded
and for each $\nu<\mu$ there are at most $2^{|\nu|+\kappa}<\mu$
such sequences into $\nu$. Thus the collapse has size $\mu$ and
preserves $\mu^+$, while its closure preserves $\kappa$. We have
\begin{equation}\label{eq:collapse}
 (\kappa^+)^{V_1}=(\mu^+)^\V,\qquad V_1\models |\mu|=\kappa .
\end{equation}
Here and below we use $\mu$ for the same ordinal in every extension.

In $V_1$, $\kappa$ is supercompact, so $\kappa^{<\kappa}=\kappa$.
Force with the product $\Q$ of Lemma~\ref{lem:product}, obtaining
$V_1[H]$. This preserves $\kappa^+$ by the chain condition. Finally
in $V_1[H]$ put $\eta=2^\kappa$ and force with
$\R=\operatorname{Col}(\kappa^+,\eta)$, obtaining $\W$.
The last forcing preserves $\kappa^+$ and adds no $\kappa$-sequences
of ordinals. Hence $2^\kappa=\kappa^+$ in $\W$. For each $X$ of
Lemma~\ref{lem:product} its $I$ still has size $\kappa^+$ and its
club $C$ is still club. In particular \eqref{eq:thin} and
\eqref{eq:club} still hold, since an additional branch would be
a new $\kappa$-sequence of ordinals.

Every factor after preparation is $\kappa$-directed closed. For a
two-step iteration and a directed set of fewer than $\kappa$ conditions,
first bound the first components from below. Below that bound, the
second components are forced to be directed, so one may take a name
for their lower bound. This proves the assertion for the finite
iteration, including any further $\kappa$-directed closed factor.
Laver's theorem therefore gives the stated indestructibility in $\W$.

\smallskip\noindent
\textit{Size of the full forcing.}
At each stage $\beta$ is still inaccessible and the next forcing has
size less than $\beta$. This follows inductively from the first two
size bounds, Lemma~\ref{lem:product}, and
$\eta^{<\kappa^+}<\beta$ in $V_1[H]$. A forcing of size below an
inaccessible preserves its regularity by the chain condition and
its strong limit property by counting names for subsets of smaller
ordinals. More explicitly, the entire iteration has a dense presentation
$\Pp$ in $\V$ of size below $\beta$. If a partial iteration already
has such a presentation, a maximal antichain bounding the size of the
next forcing gives a uniform bound below $\beta$ by regularity.
Choose a name for a surjection from this bound onto the next forcing. Deciding an index for the next component gives the next small
presentation.

Consequently $\lambda,\lambda^+$ and $\cf(\lambda)$ are preserved.
For $\xi<\lambda$ the number of simple names for subsets of $\xi$
is at most $2^{|\xi|\cdot|\Pp|}$ in $\V$, which is below $\lambda$.
Thus $\lambda$ remains strong limit. By Solovay's theorem
\cite{Solovay}, the singular cardinals hypothesis holds above a strongly
compact cardinal, so in $\W$ we have $2^\lambda=\lambda^+$.

\smallskip\noindent
\textit{Coding sequences appearing at any stage.}
Fix in $\V$ a continuous increasing cofinal sequence
$\seq{\lambda_i:i<\kappa}$ of cardinals in $\lambda$ starting at
$\beta$. Let $G$ be the generic for $\Pp$ giving $\W$. Consider in
$\W$ a sequence $\seq{A_\xi:\xi<\lambda^+}$ as in the theorem.
If one set occurs $\kappa^+$ times, use these indices. Otherwise the
range has size $\lambda^+$, since at most $\lambda$ sets each occurring
at most $\kappa$ times would account for at most $\lambda$ indices.
Pass to an injective subsequence of length $\lambda^+$ and reindex.
Any selection for the subsequence pulls back to the original sequence.

Choose in $\V$ a sequence of $\Pp$-names $\seq{\dot A_\xi:\xi<\lambda^+}$
for this injective sequence, using a name for the whole sequence and
the forcing theorem. It suffices to work below a condition in $G$
forcing that the name is a sequence of the indicated type, taking
default values off that condition. For each $i<\kappa$ let $E_i$ be
the ground set of simple names for subsets of $\lambda_i$. Such a
name is represented by a subset of $\lambda_i\times\Pp$. Every subset
of $\lambda_i$ in $\W$ has a name of this form, by recording the
conditions forcing its individual elements to belong. In $\V$,
\[
 |E_i|\le 2^{\lambda_i}<\lambda,\qquad
 |\Pow(E_i\times\Pp)|<\lambda .
\]
Fix injections $e_i:\Pow(E_i\times\Pp)\to\lambda$ there. The matrix
we need in $\V$ is
\begin{equation}\label{eq:codes}
 a(\xi,i)=e_i\bigl(\{(\sigma,p)\in E_i\times\Pp:
                          p\Vdash \sigma\in\dot A_\xi\}\bigr).
\end{equation}
If $a(\xi,i)=a(\zeta,i)$ then
\begin{equation}\label{eq:traces}
 A_\xi\cap D_i=A_\zeta\cap D_i
 \qquad\text{in }\W .
\end{equation}
Indeed any $x\in D_i$ has a name $\sigma\in E_i$. By the truth lemma,
membership in $A_\xi$ means that some $p\in G$ occurs with $\sigma$
in the table for $(\xi,i)$. The same statement holds for $(\zeta,i)$.
In particular \eqref{eq:traces} applies to new small subsets of
$\lambda_i$ as well. Since $D=\bigcup_i D_i$, the rows of $a$ are
distinct. Equality of two ground rows would contradict injectivity
in the actual extension.

\smallskip\noindent
\textit{Using the intermediate model.}
Apply \eqref{eq:matrix} in $\V$ to $a$. Obtain a row set $J$ of size
$\mu^+$ and put $B=a[J\times\kappa]$, so $|B|\le\mu$ there.
By \eqref{eq:collapse}, in $V_1$ we have $|J|=\kappa^+$ and an injection
$r:B\to\kappa$. Form in $V_1$ the family
\[
 X=\{f_\xi:\xi\in J\}\subseteq{}^\kappa\kappa,\qquad
 f_\xi(i)=r(a(\xi,i)).
\]
It has size $\kappa^+$ by distinctness of the rows. Although the
sequence of sets was chosen in $\W$, the matrix and its selected row
set are in $\V$, and the recoding is in $V_1$. Thus the product defined
in $V_1$ already has a coordinate indexed by $X$.

Let $I,C$ be the witnesses from that coordinate in the final model
and set $L=\{\xi\in J:f_\xi\in I\}$. For $i\in C$, if two selected
functions agree below $i$, then by \eqref{eq:club} they agree at $i$.
Injectivity of $r$ and \eqref{eq:traces} give equality of the associated
traces on $D_i$. Apply Lemma~\ref{lem:selection} to $A_{f_\xi}=A_\xi$
for $\xi\in L$. It gives \eqref{eq:uniform} for this $L$ of size
$\kappa^+$, as required.
\end{proof}

\section{A family that defeats every measure}\label{s:negative}

For $f,g\in{}^\kappa\lambda$ write $f<^*g$ if $f(i)<g(i)$ for
all sufficiently large $i<\kappa$. Given a $<^*$-increasing sequence
$\seq{f_\alpha:\alpha<\lambda^+}$, call a limit $\delta<\lambda^+$
\emph{good} if for some unbounded $A\subseteq\delta$ and $j<\kappa$,
\[
 \alpha<\alpha'\text{ in }A,\quad j\le i<\kappa
 \quad\Longrightarrow\quad f_\alpha(i)<f_{\alpha'}(i).
\]
Cofinality in the eventual order plays no role. The interleaving
argument leading to \eqref{eq:many} is the standard good-point
argument of Cummings, Foreman and Magidor \cite[Section 3, before Fact 3.1]{CFM}.
Compare Shelah's sparsity lemma at countable cofinality \cite[Lemma 3.23]{KMS}.
We use the resulting coordinate ranges to obstruct intersections in
every normal fine filter at once.

\begin{lem}\label{lem:good}
Suppose $\cf(\lambda)=\kappa<\lambda$ and
$\seq{f_\alpha:\alpha<\lambda^+}$ is a $<^*$-increasing sequence
in $\lfun$. Suppose $E\subseteq\lambda^+$ is club and every point
of $E$ of cofinality $\kappa^+$ is good. Then there are $\lambda^+$
distinct subsets of $\D$, each in every normal fine filter, such that
the intersection of any $\kappa^+$ of them is disjoint from a cone $C_i$
for some $i<\kappa$.
\end{lem}
\begin{proof}
Fix $I\in[E]^{\kappa^+}$. Retain its first $\kappa^+$ elements in
increasing order and denote their supremum by $\delta$. Then
$\delta\in E$ and $\cf(\delta)=\kappa^+$ by regularity. Choose $A,j$
witnessing goodness at $\delta$. Recursively choose triples
\[
 a_\xi<b_\xi<c_\xi<\delta\qquad(\xi<\kappa^+)
\]
with $a_\xi,c_\xi\in A$, $b_\xi\in I$, each triple above all earlier
triples. This is possible since any earlier stage uses a bounded
subset of $\delta$ and both sets are unbounded there. Choose
$j_\xi\ge j$ below $\kappa$ such that
$f_{a_\xi}(i)<f_{b_\xi}(i)<f_{c_\xi}(i)$ for all $i\ge j_\xi$.
For $\kappa^+$ many $\xi$ the bound $j_\xi$ has the same value $i_*$.
On these triples the middle values increase strictly at each
$i\ge i_*$, by comparison of their endpoints in $A$. In particular
\begin{equation}\label{eq:many}
 \bigl|\{f_\alpha(i):\alpha\in I\}\bigr|=\kappa^+
 \qquad(i_*\le i<\kappa).
\end{equation}

For $\alpha\in E$ put
\[
 B_\alpha=\{x\in\D:f_\alpha[x\cap\kappa]\subseteq x\}.
\]
This is the diagonal intersection of $C_{f_\alpha(i)}$ at positions
$i<\kappa$, with $D$ at the remaining positions. It belongs to every
normal fine filter. If $x\in C_{i_*}\cap\bigcap_{\alpha\in I}B_\alpha$,
then $x$ contains all the values in \eqref{eq:many} at $i_*$, contrary
to $|x|<\kappa$. This proves the cone assertion. In particular no set
$B_\alpha$ can occur at $\kappa^+$ indices, since any one $B_\alpha$
meets every singleton cone by closing a singleton under the indicated
function in countably many steps. Hence there are $\lambda^+$ distinct
sets, and we may keep one representative for each.
\end{proof}

We give the preservation details of the forcing from
\cite[Definition 2.10 and Propositions 2.11--2.14]{LM}. The distributivity
will let us keep each old ultrafilter.

\begin{prop}[Levine--Mildenberger]\label{prop:scale}
Suppose $\cf(\lambda)=\kappa<\lambda$, $2^\lambda=\lambda^+$ and
$\seq{\rho_i:i<\kappa}$ is a strictly increasing sequence of regular
cardinals above $\kappa$ cofinal in $\lambda$. There is a
$\kappa^+$-directed closed forcing $\G$ preserving all cardinals and
cofinalities, adding no sequences of ordinals of length at most
$\lambda$, and adding a $<^*$-increasing sequence of length $\lambda^+$
in $\prod_{i<\kappa}\rho_i$ good at every point of cofinality greater
than $\kappa$ below $\lambda^+$.
\end{prop}

\begin{proof}
Conditions are $<^*$-increasing sequences
$\seq{f_\nu:\nu\le\gamma}$ in the product, where $\gamma<\lambda^+$,
with goodness required at every $\delta\le\gamma$ of cofinality
greater than $\kappa$. Order by end extension and call $\gamma$ the
height. One can always append a function strictly above the last
function everywhere.

Compatible conditions are comparable. A directed set of size at most
$\kappa$ with no strongest condition has a union with domain a limit
$\delta$ of cofinality at most $\kappa$. Append at $\delta$ a function
strictly bounding all the last functions of the directed set at every
coordinate. This is possible since $\rho_i$ is regular above $\kappa$,
and it gives an eventual strict upper bound for the union. There is
no goodness requirement at $\delta$. This proves directed closure.

Given $\lambda$ dense open sets and an initial condition, construct
a descending sequence $\seq{p_\xi:\xi<\lambda}$ meeting them, at
strictly increasing heights $\gamma_\xi$. Write $u_\xi$ for the last
function of $p_\xi$ and let $t_\xi$ be the least $i$ with
$\xi<\rho_i$. Arrange that
\begin{equation}\label{eq:dense}
 \eta<\xi,\quad i\ge t_\xi\quad\Longrightarrow\quad
 u_\eta(i)<u_\xi(i).
\end{equation}
At stage $\xi$, first take a lower bound for the earlier conditions
as specified below, using the initial condition at zero. Extend into
the $\xi$-th dense open set. Then append $u_\xi$ strictly above the
current last function everywhere and also above all $u_\eta$ for
$\eta<\xi$ on the tail $i\ge t_\xi$. On that tail $\rho_i$ is regular and greater than $|\xi|$.

At a limit $\zeta<\lambda$ take the union of the previous conditions
and append a function at $\delta=\sup_{\xi<\zeta}\gamma_\xi$.
The earlier last indices are cofinal there and witness goodness if
required, since \eqref{eq:dense} holds for all their pairs on the
common tail $i\ge t_\zeta$. On that tail take a strict upper bound
for the earlier last functions at each coordinate, using regularity
again. Assign zero elsewhere. This bounds every function in the
union eventually and gives the required lower bound. At the final
stage $\lambda$, take a cofinal subsequence of length $\kappa$ and
use the directed closure already proved. Thus the intersection of
$\lambda$ dense open sets is dense. Applied to decisions of coordinates
of names, this proves the assertion about sequences.

Conditions of height at least $\sigma$ are dense for each
$\sigma<\lambda^+$. Induct on $\sigma$, appending at successors and
at limits meeting a cofinal sequence of the earlier dense open
requirements, of length at most $\lambda$. The generic union therefore
has the required length and goodness. Finally,
$|\G|\le(2^\lambda)^\lambda=\lambda^+$, so the $\lambda^{++}$-chain
condition preserves cardinals and cofinalities at least $\lambda^{++}$.
Any collapse or cofinality drop at or below $\lambda^+$ would require
a new sequence of ordinals of length at most $\lambda$.
\end{proof}

\begin{cor}\label{cor:one}
Relative to one supercompact cardinal, it is consistent that $\kappa$
is supercompact, $\lambda>\kappa$ is strong limit of cofinality
$\kappa$, and every supercompactness measure $U$ on $\D$ fails
$\Gal(U,\kappa^+,2^\lambda)$. No assumption on $2^\kappa$ is needed.
\end{cor}
\begin{proof}
Prepare $\kappa$ by Laver's theorem. In the prepared model take
$\lambda$ to be the limit of a continuous iteration of the power-set
cardinal operation of length $\kappa$ starting above $\kappa$.
Solovay's theorem gives $2^\lambda=\lambda^+$. Choose regular cardinals
$\rho_i$ as in Proposition~\ref{prop:scale} and force with $\G$.
It is $\kappa$-directed closed, so $\kappa$ remains supercompact.
The arithmetic at $\lambda$ is preserved. Apply Lemma~\ref{lem:good}
with $E=\lambda^+$ to the generic sequence.
\end{proof}

\section{Keeping the measure fixed}\label{s:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Start in $\V$ with two supercompact cardinals $\kappa<\beta$.
Apply Proposition~\ref{prop:ground} and then Theorem~\ref{thm:positive}
to obtain $\W$. For each measure $U$,
apply \eqref{eq:uniform} to any sequence of $\lambda^+$ members of
$U$. It yields the positive conclusion since
$2^\kappa=\kappa^+$ and $2^\lambda=\lambda^+$.

In $\W$ choose regulars above $\kappa$ cofinal in $\lambda$ as in
Proposition~\ref{prop:scale}. Let $K$ be generic over $\W$ for the
corresponding $\G$. Indestructibility preserves the supercompactness
of $\kappa$. By Proposition~\ref{prop:scale} this extension preserves
all cardinals and cofinalities and adds no subsets of $\lambda$.
In particular it preserves the indicated values of the power-set
function and the strong limit property of $\lambda$.

In $\W$ we have $|D|=\lambda$. Indeed each $x\in D$ is bounded in
$\lambda$, and each bounded domain has fewer than $\lambda$ subsets
by the strong limit property. Singletons give the reverse inequality.
The domain $D$ is unchanged. Using an enumeration of $D$ in $\W$,
any sequence of at most $\lambda$ subsets of $D$ in the extension
can be coded by a subset of $\lambda\times\lambda$ and its length.
Such a code is old. Consequently
\[
 \Pow(D)^{\W[K]}=\Pow(D)^\W,\qquad
 \bigl({}^{\lambda}\Pow(D)\bigr)^{\W[K]}
      =\bigl({}^{\lambda}\Pow(D)\bigr)^\W .
\]
The first equality preserves ultrafilterhood for each old $U$.
The second preserves the tests for completeness and normality.
Fineness is immediate. In particular every old $U$ is still a
supercompactness measure, and every $\kappa^+$-sized subfamily of
it in the extension already belongs to $\W$.

By Lemma~\ref{lem:good} applied in $\W[K]$, a single family witnesses
failure for all measures, including any new ones. Its members belong
to $\W$ individually. If the family itself belonged to $\W$, then,
by cardinal preservation, it would have size $\lambda^+$ there.
An old measure exists by supercompactness. Applying part~(ii) to
that measure would give an old selection of size $\kappa^+$ whose
intersection still belongs to it, a contradiction.
\end{proof}

\begin{cor}\label{cor:closed}
In $\W$, every $Y\subseteq{}^\kappa\lambda$ of size $\lambda^+$
contains a closed $Z$ of size $\kappa^+$ with $|T_i(Z)|<\kappa$
for every $i<\kappa$. In $\W[K]$ this assertion fails even if the
requirement of closedness is omitted.
\end{cor}
\begin{proof}
In $\W$ enumerate $Y$ without repetitions as
$\seq{y_\xi:\xi<\lambda^+}$. Fix an injection $p:\kappa\times\lambda
\to\lambda$. Apply the construction in Theorem~\ref{thm:positive} to
the distinct sets $A_\xi=\{\{p(j,y_\xi(j))\}:j<\kappa\}\subseteq D$.
It yields the closed family $I=\{f_\xi:\xi\in L\}$ of codes and
a bijection $e:f_\xi\mapsto y_\xi$ onto $Z=\{y_\xi:\xi\in L\}$.
This map is continuous. For $\xi\in L$ and $i<\kappa$, use $\cf(\lambda)=\kappa$
to choose $t<\kappa$ with $p(j,y_\xi(j))<\lambda_t$ for every $j<i$.
Agreement of codes through $t$ gives equality of traces on $D_t$ by
\eqref{eq:traces}, so the corresponding functions agree below $i$.

Let $F$ be a nonprincipal $\kappa$-complete ultrafilter on $\kappa$,
available by supercompactness. For any $\kappa$-sequence in $I$, take its coordinatewise $F$-limit as in
Lemma~\ref{lem:selection}. By \eqref{eq:thin} the limit lies in $I$, and
by completeness every basic neighborhood contains $F$-almost all terms.
By continuity every $\kappa$-sequence in $Z$ likewise has an $F$-limit in $Z$. If some $T_i(Z)$ had size at least $\kappa$,
a sequence with pairwise distinct restrictions to $i$ could have
no such limit. Finally, for $y\in[T(Z)]$ choose $z_i\in Z$ extending
$y\rest i$ for each $i<\kappa$. The sequence converges along $F$ to
$y$ since $F$ contains every tail. Uniqueness of the limit gives
$y\in Z$. In $\W[K]$ the range of the sequence from
Proposition~\ref{prop:scale} is a counterexample by \eqref{eq:many}
at length $i_*+1$.
\end{proof}

\topic{The two sharp bounds}
At the fixed pair of Theorem~\ref{thm:main}, the largest cardinal
$\theta$ for which $\Gal(U,\theta,2^\lambda)$ holds is $\kappa^+$
in $\W$ and $\kappa$ in $\W[K]$, by
Proposition~\ref{prop:bounds} and monotonicity. Can the positive model, with $\kappa$
supercompact and $2^\kappa=\kappa^+$, be obtained from one supercompact cardinal? Only Proposition~\ref{prop:ground} uses the second supercompact cardinal.

\appendix
\titleformat{\section}{\large\bfseries\color{ink}}{Appendix \thesection.}{.6em}{}
\section{An alternative proof from a 2-huge cardinal}\label{s:huge}

Here a single embedding supplies the matrix transfer by reflecting
a set of rows, as in Levinski, Magidor and Shelah
\cite[Theorem 5, Claim 1]{LMS}. Compare also \cite[Proposition 2.11]{EH}.

\begin{prop}\label{prop:rank}
Given a 2-huge cardinal, there is a rank initial segment $\V$
satisfying $\mathsf{ZFC}$ in which clauses~\textup{(i)--(iii)} of
Proposition~\ref{prop:ground} hold for some $\kappa,\mu,\beta,\lambda$.
\end{prop}

\begin{proof}
Work temporarily in an ambient universe $V$. Take an elementary
embedding $j:V\to N$ into a transitive inner model witnessing
$2$-hugeness, with
\[
 \operatorname{crit}(j)=\alpha,\qquad
 j(\alpha)=\beta,\qquad j(\beta)=\gamma,\qquad {}^\gamma N\subseteq N .
\]
Use the usual embedding obtained from a set ultrafilter, so its
restrictions to sets are available in $V$ \cite[Section 7]{Kara}.
Since $\alpha$ is inaccessible, $\beta$ is inaccessible in $N$.
Closure transfers this to $V$. Now $\gamma$ is inaccessible in $N$
by elementarity, hence also in $V$. Indeed all subsets of ordinals
below $\gamma$ and all sequences of ordinals of length at most $\gamma$
are in $N$. In particular a short cofinal sequence could not be lost
and the power-set bounds computed in $N$ remain bounds in $V$.
Induction on rank, using that each $V_\xi$ for $\xi<\gamma$ has size
less than $\gamma$, gives $V_\gamma^N=V_\gamma^V$. Set $\V=V_\gamma^V$.

\smallskip\noindent
\textit{Supercompactness in $\V$.}
For $\nu<\tau$ let $S(\nu,\tau)$ assert that $\nu$ is an uncountable
cardinal and for each cardinal $\zeta$ with $\nu\le\zeta<\tau$ there
is a normal fine $\nu$-complete ultrafilter on $P_\nu(\zeta)$.
For $\tau\le\gamma$ this is absolute between $V$ and $N$.
For each individual $\zeta$, the ultrafilter and all sets and
sequences testing its properties have rank below $\gamma$.

In $V$ we have $S(\alpha,\beta)$. For $\alpha\le\zeta<\beta$ take
the ultrafilter derived from $j$ at $j\im\zeta$. Indeed this set
belongs to $N$ and has size $\zeta<j(\alpha)$ there. Membership of
$j\im\zeta$ in $j(A)$ defines an $\alpha$-complete ultrafilter since
$j$ fixes every ordinal below $\alpha$ and thus preserves intersections
indexed by any such ordinal.
Fineness follows from $j(\xi)\in j\im\zeta$ for $\xi<\zeta$, and
normality follows since these are all the elements of the seed.

Consequently $N$ satisfies $\exists\nu<j(\alpha)\ S(\nu,j(\alpha))$,
witnessed by $\alpha$. Reflect to obtain $\kappa<\alpha$ with
$S(\kappa,\alpha)$ in $V$. As $j(\kappa)=\kappa$, elementarity gives
$S(\kappa,\beta)$ in $N$ and absoluteness gives it in $V$. Apply
elementarity once more to get $S(\kappa,\gamma)$ in $N$, hence in $V$.
This is precisely the supercompactness of $\kappa$ required in $\V$.

\smallskip\noindent
\textit{The two singulars and the matrix.}
Using the iteration of Section~\ref{s:ground}, set
\[
 \mu=b_\kappa(\alpha),\qquad \lambda=b_\kappa(\beta).
\]
Inaccessibility of $\beta$ and $\gamma$ gives
$\alpha<\mu<\beta<\lambda<\gamma$. Both $\mu$ and $\lambda$ are strong limits of cofinality $\kappa$.
The agreement below $\gamma$ gives $j(\mu)=\lambda$ and
$j(\mu^+)=\lambda^+$.

For a matrix $a$ as in \eqref{eq:matrix} in $V$, consider $j(a)$
in $N$. Closure puts $j\im\lambda^+$ and $j\im\lambda$ in $N$.
Their increasing enumerations witness their sizes $\lambda^+$ and
$\lambda$ there. Since $j$ fixes every $i<\kappa$, we have
\[
 j(a)[(j\im\lambda^+)\times\kappa]\subseteq j\im\lambda .
\]
Thus $j\im\lambda^+$ witnesses in $N$ the image of the required
existence assertion. Reflecting gives $J$ in $V$. The matrix, row set
and cardinality witnesses all have rank below $\gamma$. Hence
\eqref{eq:matrix} holds in $\V$.
\end{proof}

Applying Theorem~\ref{thm:positive} in $\V$ and repeating the argument
of Section~\ref{s:finish} gives the fixed-measure conclusion of
Theorem~\ref{thm:main} relative to the consistency of a 2-huge cardinal.

\topic{Formal verification}
Lean~4.36.0 constructs well-founded models of $\mathsf{ZFC}$ for
Theorem~\ref{thm:main} under either hypothesis and for Corollary~\ref{cor:one}.
The formal proofs differ in the transfer and parts of the forcing.
They do not formalize a syntactic consistency implication.\\
\href{https://github.com/SerafimBatzoglou/supercompact-galvin/tree/689b2ebf71881ef70b8915af429d2eaabeace281}{\texttt{github.com/SerafimBatzoglou/supercompact-galvin}
(commit \texttt{689b2ebf71})}.

\topic{Contributions}
Serafim Batzoglou selected the question and directed the research.
He understands the theorem and its significance and has not independently
checked the proof. GPT 6.3 Astra in OpenAI Codex developed the arguments,
searched the literature, wrote the Lean proofs and drafted the paper.

\begingroup
\fontsize{9.6}{11.2}\selectfont

\endgroup

\begin{thebibliography}{LMSch}
\setlength{\itemsep}{1pt plus .4pt}
\setlength{\parskip}{0pt}
\bibitem[BGS]{BGS}
T.~Benhamou, S.~Garti, and S.~Shelah,
\href{https://doi.org/10.1090/proc/16198}{Kurepa trees and the failure of the Galvin property},
\emph{Proc. Amer. Math. Soc.} \textbf{151} (2023), 1301--1309.

\bibitem[BW]{BW}
T.~Benhamou and B.-Z.~Weltsch,
\href{https://doi.org/10.1017/jsl.2026.10216}{Supercompact measures and the Galvin property},
\emph{J. Symbolic Logic} (2026), First View, 1--24.

\bibitem[CFM]{CFM}
J.~Cummings, M.~Foreman, and M.~Magidor,
\href{https://doi.org/10.1016/j.apal.2004.04.002}{Canonical structure in the universe of set theory: part one},
\emph{Ann. Pure Appl. Logic} \textbf{129} (2004), 211--243.

\bibitem[EH18]{EHearly}
M.~Eskew and Y.~Hayut,
\href{https://doi.org/10.1090/tran/7260}{On the consistency of local and global versions of Chang's conjecture},
\emph{Trans. Amer. Math. Soc.} \textbf{370} (2018), 2879--2905.
\href{https://arxiv.org/pdf/1607.04904#page=3}{Preprint, arXiv:1607.04904}.

\bibitem[EH21]{EH}
M.~Eskew and Y.~Hayut,
\href{https://doi.org/10.1007/s40879-021-00459-8}{Global Chang's Conjecture and singular cardinals},
\emph{Eur. J. Math.} \textbf{7} (2021), 435--463.

\bibitem[G]{Goldberg}
G.~Goldberg,
\href{https://doi.org/10.1142/S0219061321500173}{The Ultrapower Axiom and the GCH},
\emph{J. Math. Log.} \textbf{21} (2021), no.~3, 2150017.

\bibitem[K]{Kara}
A.~Karagila,
\href{https://karagila.org/files/LC-2025.pdf}{\emph{Large Cardinals}},
lecture notes, version of 13 April 2026.

\bibitem[KMS]{KMS}
M.~Kojman, D.~Milovich, and S.~Spadaro,
\href{https://doi.org/10.1007/s11856-014-1101-4}{Noetherian type in topological products},
\emph{Israel J. Math.} \textbf{202} (2014), 195--225.
\href{https://dkmj.org/academic/nt.product.pdf}{Authors' version}.

\bibitem[La]{Laver}
R.~Laver,
\href{https://doi.org/10.1007/BF02761175}{Making the supercompactness of $\kappa$
indestructible under $\kappa$-directed closed forcing},
\emph{Israel J. Math.} \textbf{29} (1978), 385--388.

\bibitem[LM]{LM}
M.~Levine and H.~Mildenberger,
\emph{Good scales and non-compactness of squares},
\href{https://arxiv.org/abs/2412.16071v4}{arXiv:2412.16071v4} (2026).

\bibitem[LMS]{LMS}
J.-P.~Levinski, M.~Magidor, and S.~Shelah,
\href{https://doi.org/10.1007/BF02937302}{Chang's conjecture for $\aleph_\omega$},
\emph{Israel J. Math.} \textbf{69} (1990), 161--172.

\bibitem[LMSch]{LMSch}
P.~L\"ucke, L.~Motto Ros, and P.~Schlicht,
\href{https://doi.org/10.1007/s11856-016-1435-1}{The Hurewicz dichotomy for generalized Baire spaces},
\emph{Israel J. Math.} \textbf{216} (2016), 973--1022.
\href{https://arxiv.org/abs/1506.03364}{arXiv:1506.03364}.

\bibitem[S]{Solovay}
R.~M.~Solovay,
Strongly compact cardinals and the GCH,
in \emph{Proceedings of the Tarski Symposium},
Proc. Sympos. Pure Math., vol.~25, Amer. Math. Soc., Providence, RI,
1974, 365--372.
\end{thebibliography}
\end{document}